\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[font=small,labelfont=bf,labelsep=period,hypcap=false]{caption}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\hypersetup{pdftitle={Graceful labelings of spiders with twelve or thirteen legs},
  pdfauthor={Bogdan Dumitru, Mihai Nacu},
  pdfsubject={Graceful labelings of spiders},
  pdfkeywords={graceful labeling, alpha-labeling, spider, graceful tree conjecture, computer-assisted proof},
  pdflang={en},bookmarksnumbered=true}
\usepackage{etoolbox}
\apptocmd{\thebibliography}{%
  \raggedright
  \setlength{\itemsep}{0.5\baselineskip}%
  \setlength{\parsep}{0pt}%
  \interlinepenalty=10000\relax
}{ }{\PackageError{paper}{Cannot set bibliography spacing}{}}

\newtheorem{thml}{Theorem}

\newtheorem{mytheorem}{Theorem}[section]
\newtheorem{mylemma}[mytheorem]{Lemma}
\newtheorem{myproposition}[mytheorem]{Proposition}
\newtheorem{mycorollary}[mytheorem]{Corollary}
\theoremstyle{definition}

\newtheorem{myexample}[mytheorem]{Example}
\numberwithin{equation}{section}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ce}[1]{\left\lceil #1\right\rceil}

\title{Graceful labelings of spiders with twelve or thirteen legs}
\author{Bogdan Dumitru \and Mihai Nacu}
\newcommand{\authoraddress}[2]{%
  \par\noindent #1\\
  Faculty of Mathematics and Computer Science, University of Bucharest, Romania\\
  \textit{Email address:} \href{mailto:#2}{\nolinkurl{#2}}\par\medskip}
\newcommand{\authoraddresses}{%
  \par\bigskip\noindent\begin{minipage}{\linewidth}\small
  \authoraddress{Bogdan Dumitru}{bogdan.dumitru@fmi.unibuc.ro}
  \authoraddress{Mihai Nacu}{mihainacu906@gmail.com}
  \end{minipage}\par}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove that every spider with twelve or thirteen legs is graceful.
The lengths of the legs are arbitrary. More generally, we may allow
any number of legs of length one provided that at most thirteen legs
have length greater than one. We use a division of the legs into two
groups. In one group we require a graceful labeling with the hub
labeled \(0\), and in the other we require in addition that all edges
cross the same cut. We prove that any five legs of lengths at least
two admit the latter labeling if the longest has length at least \(21\).
This bound is best possible. We also give conditions under which eight
or nine legs can be chosen for the first group. The proof is
computer-assisted. For unbounded lengths the computation verifies
coverings by systems of linear inequalities over the integers.
\end{abstract}

\section{Introduction}\label{sec:intro}

A \emph{graceful labeling} of a tree with \(m\) edges assigns the integers
\(0,\dots,m\) bijectively to the vertices so that the absolute differences
of the labels along the edges are \(1,\dots,m\), each occurring once.
The graceful tree conjecture of Ringel and Kotzig asserts that every
tree is graceful~\cite{Rosa67}. For a survey of the results on this
conjecture see Gallian~\cite{Gallian}.

For a list \(L=(\ell_1,\dots,\ell_n)\) of positive integers, let \(S(L)\)
be the tree obtained from paths of lengths \(\ell_1,\dots,\ell_n\) by
identifying one end of each. We call \(S(L)\) a \emph{spider}, the common
vertex its \emph{hub} and the paths its \emph{legs}.

Huang, Kotzig and Rosa~\cite{HKR} proved that every tree with at most
four leaves is graceful. For spiders, Panpa, Imnang and
Wasuanankul~\cite{Panpa} proved the result for at most five legs.
Rhys~\cite{Rhys7,Rhys6} and Sato~\cite{Sato7} treated six and seven
legs, and Sato~\cite{Sato} settled eight, nine and ten.

One can also count only the legs of length at least two. Panpa and
Poomsa-ard~\cite{PanpaPoomsaArd} proved that a spider is graceful if
at most four of its legs have length at least two. In~\cite[Theorem~A]{Eleven}
we raised this bound to eleven.

Our result is the following.

\begin{thml}\label{th:main}
Every spider with twelve or thirteen legs is graceful. More generally,
a spider is graceful if at most thirteen of its legs have length at
least two.
\end{thml}

\medskip
\noindent\textbf{The choice of the legs.}
As in~\cite{Eleven}, call a list \emph{hub-zero} if its spider
admits a graceful labeling with hub label \(0\). Following
Sato~\cite{Sato}, call the list \emph{supplied} if we can choose such
a labeling and an integer \(K\) so that each edge joins a label at
most \(K\) to a label greater than \(K\). Thus a supplied labeling
is an \(\alpha\)-labeling with the hub labeled \(0\).

For a list \(L\) of twelve or thirteen lengths, all at least two,
we shall prove
\begin{equation}\label{eq:split}
\text{\(L\) is hub-zero or can be divided into a supplied and a hub-zero list.}
\end{equation}
In the second case we can glue the two labelings at the hub.
In both cases we can add any number of legs of length one
(Lemma~\ref{lem:glue}).

By Sato's four-leg theorem~\cite[Theorem 3.3]{Sato}, four legs are
supplied as soon as one of them has length at least \(13\). With
twelve legs we therefore try to choose eight for a hub-zero labeling,
leaving a long leg among the other four. At the end of
\cite[Section~9]{Eleven} we treated twelve lengths in \([2,30]\).
Here we show that we can choose a hub-zero eight among \emph{any}
eleven lengths in this interval. The longest of the twelve legs
can then be arbitrarily long. Similarly, we can choose a hub-zero
nine among any twelve lengths in \([2,24]\).

With thirteen legs it would be useful to choose only eight.
The following result allows us to do so.

\begin{thml}\label{th:five}
Let \(2\le a\le b\le c\le d\le n\). If \(n\ge21\), then
\((a,b,c,d,n)\) is supplied. The bound \(21\) is best possible.
\end{thml}

For instance, take any eight lengths between \(100\) and \(200\).
They form a hub-zero list by Proposition~\ref{prop:windows} below.
We may add five legs of any lengths at least two, provided at least
one of them has length at least \(21\). Theorem~\ref{th:five}
and gluing give a graceful labeling. The same argument applies
whenever the largest of the eight lengths is at most twice the
smallest.

\medskip
\noindent\textbf{Plan of the proof.}
We first describe the labelings of the hub-zero group and the
finite computations used to choose it. In Section~\ref{sec:five}
we prove Theorem~\ref{th:five} by a construction in a rectangular
array. We then give the remaining choices of the two groups.
After fixing the parities of the lengths, each choice gives a
system of sufficient conditions in linear integer arithmetic.
Sections~\ref{sec:cover}--\ref{sec:verification} describe how we
check that the choices cover all lists. The proof does not impose
an upper bound on the lengths.

\section{Labelings and gluing}\label{sec:glue}

Write \([a,b]\) for the integers from \(a\) to \(b\). For a list \(A\)
of leg lengths put
\[
 |A|=\sum_{a\in A}a,\qquad K(A)=\sum_{a\in A}\fl{a/2}.
\]
Equal lengths are counted with their multiplicities. In a supplied
labeling of \(S(A)\) the labels in \([0,K]\) are on the vertices at even
distance from the hub. There are \(1+K(A)\) of these vertices, so
\(K=K(A)\). We call \(K\) the \emph{cut} of the labeling.

\begin{mylemma}[Gluing {\cite[Lemmas 2.4 and 2.5]{Sato}}]\label{lem:glue}
If \(L\) satisfies~\eqref{eq:split}, then \(S(L)\) is graceful, and so is
every spider obtained from it by adding legs of length one.
\end{mylemma}
\begin{proof}
If the hub has label \(0\) and the largest label is \(q\), we may add a
leg of length one by giving its end the label \(q+1\). This proves the
lemma when \(L\) is hub-zero.

Otherwise write \(L=(A,B)\), where \(A\) is supplied and \(B\) is
hub-zero. Add the legs of length one to \(B\) first. Denote the enlarged
list again by \(B\) and put \(m=|A|\), \(q=|B|\) and \(K=K(A)\).
Add \(K\) to all labels of \(S(B)\). On \(S(A)\) replace \(x\) by
\[
 \begin{cases}
 K-x&\text{if }x\le K,\\
 m+q+K+1-x&\text{if }x>K.
 \end{cases}
\]
Both hubs now have label \(K\). The other labels on \(S(A)\) are
\([0,K-1]\) and \([K+q+1,m+q]\), and those on \(S(B)\) are
\([K+1,K+q]\). A difference \(d\) on \(S(A)\) becomes \(m+q+1-d\)
since its edge crosses the cut. The differences on \(S(A)\) are
therefore \([q+1,q+m]\), and those on \(S(B)\) remain \([1,q]\).
\end{proof}

\begin{myexample}\label{ex:glue}
Take \(A=(3)\) with labels \(0,3,1,2\), and \(B=(2)\) with labels
\(0,2,1\), starting at the hub. Add a leg of length one to \(B\) and
give its end the label \(3\). Since \(K=1\), after gluing the label
of the hub is \(1\) (Figure~\ref{fig:glue}). The three legs give the
differences \(4,5,6\), then \(2,1\), then \(3\).
\end{myexample}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.02cm,y=.75cm,
  vertex/.style={circle,draw,inner sep=0pt,minimum size=5.1mm,font=\small},
  hub/.style={vertex,fill=black!18}]
\node[hub] (a) at (0,0) {\(0\)};
\node[vertex] (a1) at (1,0) {\(3\)};
\node[vertex] (a2) at (2,0) {\(1\)};
\node[vertex] (a3) at (3,0) {\(2\)};
\draw (a)--(a1)--(a2)--(a3);
\node at (4,0) {\(+\)};
\node[hub] (b) at (5,0) {\(0\)};
\node[vertex] (b1) at (6,.78) {\(2\)};
\node[vertex] (b2) at (7,.78) {\(1\)};
\node[vertex] (b3) at (6,-.78) {\(3\)};
\draw (b)--(b1)--(b2) (b)--(b3);
\draw[->] (7.55,0)--(8.55,0);
\node[hub] (c) at (12.2,0) {\(1\)};
\node[vertex] (c1) at (11.2,0) {\(5\)};
\node[vertex] (c2) at (10.2,0) {\(0\)};
\node[vertex] (c3) at (9.2,0) {\(6\)};
\node[vertex] (c4) at (13.2,.78) {\(3\)};
\node[vertex] (c5) at (14.2,.78) {\(2\)};
\node[vertex] (c6) at (13.2,-.78) {\(4\)};
\draw (c)--(c1)--(c2)--(c3) (c)--(c4)--(c5) (c)--(c6);
\end{tikzpicture}
\caption{The labelings in Example~\ref{ex:glue}. The shaded vertices
are the hubs. The new leg of length one has end label \(3\) before
gluing and \(4\) afterwards.}
\label{fig:glue}
\end{figure}

\section{Choosing the labels on the legs}\label{sec:bands}

We adapt the nested bands of~\cite[Lemma~4.1]{Eleven} to find a
hub-zero group. As in~\cite[Section~2]{Sato}, we may label the first
vertex after the hub on some legs before dividing the remaining
labels into blocks.
We use the following results on paths
\cite{Rosa77,Cattell}, in the form given in~\cite[Lemma 2.7]{Sato}.

\begin{mytheorem}\label{th:paths}
Let \(w\ge1\). There is a path through the labels \([1,w]\) starting
at any prescribed label and having differences \(1,\dots,w-1\).
Divide the interval into two consecutive blocks whose sizes differ by at
most one. If the starting label is in a block of size \(\ce{w/2}\), we
can require each edge to join the two blocks, except possibly when
\(w\equiv1\pmod4\), \(w\ge5\), and the starting label is the middle
of the larger block.
\end{mytheorem}

We call a path in the second assertion \emph{alternating}.

Let \(C\) be supplied, \(m=|C|\), \(s=K(C)\). We wish to add legs of
lengths \(t_1,\dots,t_b\), all at least two, keeping the hub label \(0\).
Choose \(r\) of the legs and number these from \(0\) to \(r-1\).
Write \(w_i=t_i-1\) if leg \(i\) is numbered and \(w_i=t_i\) otherwise.
Put
\[
 R_i=w_i+\dots+w_b,\qquad R_{b+1}=0,\qquad Q=R_1.
\]
We use the differences \(R_1,\dots,R_b\) in some order \(\pi\).
For \(1\le i\le b\) put
\[
 x_i=
 \begin{cases}
 R_{\pi(i)} & \text{if leg \(i\) is unnumbered},\\
 m+Q+1+u-R_{\pi(i)} & \text{if leg \(i\) has number \(u\)}.
 \end{cases}
\]

Start with the interval \([s+1,s+Q]\). At step \(i<b\) choose one end
of the current interval. Let \(d_i\) be the distance of \(x_i\) from
that end, measured into the interval. Require
\begin{equation}\label{eq:start}
  0\le 2d_i<w_i,\qquad d_i=0\ \text{or}\ w_i\ne4d_i+1.
\end{equation}
Remove \(\ce{w_i/2}\) labels at the chosen end and \(\fl{w_i/2}\) at
the other. At step \(b\) require only that \(x_b\) belong to the
remaining interval.

\begin{mylemma}\label{lem:bands}
If the choices above can be made, the list \((C,t_1,\dots,t_b)\) is
hub-zero.
\end{mylemma}
\begin{proof}
Add \(Q\) to the labels greater than \(s\) on \(S(C)\). This gives
the differences \([Q+1,Q+m]\). On a leg numbered \(u\) give the first
vertex after the hub the label \(m+Q+1+u\). Its edge at the hub has
the same difference. The unused labels are now \([s+1,s+Q]\).

At step \(i\) the first unused vertex of leg \(i\) receives \(x_i\).
The edge to its predecessor, which may be the hub, has difference
\(R_{\pi(i)}\). For \(i<b\), put the two removed blocks next to one
another. Condition~\eqref{eq:start} allows us to use the second part of
Theorem~\ref{th:paths}, starting at the position of \(x_i\) in its
block. Moving the blocks back apart adds \(R_{i+1}\) to each internal
difference. Thus the differences within the path are
\([R_{i+1}+1,R_i-1]\). The same formula holds for the last path by
the first part of the theorem. Together with the \(b\) differences
\(R_{\pi(i)}\) these give \([1,Q]\).
\end{proof}

\begin{myexample}\label{ex:family}
We write powers for repeated lengths. For every \(t\ge13\) the list
\((2^4,3,t^3)\) is hub-zero. Take \(C=(2,2,t)\), which is supplied
by~\cite[Theorem 3.2]{Sato}. Put \(h=\fl{t/2}\), so \(s=h+2\).
Use the order \((t,3,2,2,t)\) for the other legs and number only the
first, giving it number \(0\). Then
\[
 (R_1,\dots,R_5)=(2t+6,t+7,t+4,t+2,t).
\]
Use these differences in the order \(5,4,3,1,2\). The starting labels
and distances are as follows.
\[
\begin{array}{c@{\qquad}ccccc}
 i&1&2&3&4&5\\
 \hline
 w_i&t-1&3&2&2&t\\
 x_i&2t+11&t+2&t+4&2t+6&t+7\\
 \text{end}&\text{high}&\text{low}&\text{low}&\text{high}&\text{low}\\
 d_i&h-3&0&0&0&1
\end{array}
\]
For the first leg \(0\le2h-6<t-1\) and \(4(h-3)+1>t-1\).
For the next three the starting label is an endpoint. On the last
leg we have \(t\) labels left and start at the second. Hence
Lemma~\ref{lem:bands} applies. In particular any twelve-leg list
containing these eight lengths is settled if one of the other four
lengths is at least \(13\).
\end{myexample}

\subsection{Using a leg twice}\label{sec:split}

In Lemma~\ref{lem:bands}, once we start filling a path, we finish
it. For thirteen legs we sometimes fill part of one leg, use the
other legs, and then return to the first leg. We need to know where
the first part ends.

\begin{mylemma}\label{lem:end}
An alternating path on \([1,2t]\) with differences \(1,\dots,2t-1\)
has endpoints differing by \(t\).
\end{mylemma}
\begin{proof}
The endpoints are in different blocks. Denote them by \(a\le t<b\).
In the sum of the differences each label in the upper block occurs
with a positive sign and each label in the lower block with a negative
sign. Only the two endpoints occur once. Hence
\[
 t(2t-1)=2\sum_{j=t+1}^{2t}j-2\sum_{j=1}^t j-b+a=2t^2-b+a.
 \qedhere
\]
\end{proof}

Let \(C\) be supplied with cut \(s\). To it we add \(b\) legs of
lengths \(e,a_2,\dots,a_b\), where \(2\le b\le4\). Take a positive
integer \(t\) with \(2t<e\). This time our widths, in order, are
\[
       2t,\ a_2,\dots,a_b,\ e-2t.
\]
Let \(Q=e+\sum_{i=2}^b a_i\). As before, permute the \(b+1\)
suffix sums of the widths, obtaining \(D_1,\dots,D_{b+1}\).
Start with the interval \([s+1,s+Q]\). For each of the first \(b\)
pieces use \(D_i\) as the starting label and choose an end of the
current interval. Impose~\eqref{eq:start} and remove the two blocks
as before. Write \(d_1\) for the distance of \(D_1\) from the
chosen end. Put
\begin{equation}\label{eq:endpoint}
 y=\begin{cases}
 s+Q-t+1+d_1&\text{for a low start},\\
 s+t-d_1&\text{for a high start}.
 \end{cases}
\end{equation}

\begin{mylemma}\label{lem:split}
Suppose the first \(b\) choices are possible. For a low first start
require \(y-D_{b+1}\) to lie in the remaining interval, and for a
high first start require \(y+D_{b+1}\) to lie there. Then
\((C,e,a_2,\dots,a_b)\) is hub-zero.
\end{mylemma}
\begin{proof}
Raise the labels of \(C\) above the cut by \(Q\).
The first piece uses \(t\) labels at each end of the free interval.
By Lemma~\ref{lem:end} its last label has the same position in
the opposite block when both blocks are read in increasing order.
This gives precisely~\eqref{eq:endpoint}. The next \(b-1\) pieces
are whole legs starting at the hub. We now continue the first leg
from \(y\) by an edge of difference \(D_{b+1}\) and finish with
the unrestricted path of Theorem~\ref{th:paths}. The calculation of
the internal differences in Lemma~\ref{lem:bands} depends only on
the widths. The connecting edges use all the suffix sums once.
\end{proof}

The choice of \(t\) can be left open. We give the precise sufficient
test used in the computation. With the parities fixed, write the
conditions of Lemma~\ref{lem:split}, except for the forbidden equalities
in~\eqref{eq:start}, in the form
\[
 f+ct\ge0,\quad g-dt\ge0,\quad z\ge0\qquad(c,d>0).
\]
Here \(f,g,z\) are integral affine functions of the half lengths and
there can be several inequalities of each kind. Include \(t\ge1\)
and \(e-2t\ge1\). Let \(r\) be the number of odd lengths among
\(a_2,\dots,a_b\).

\begin{mylemma}\label{lem:project}
Assume that all the inequalities \(z\ge0\) hold and that for every
pair consisting of a lower and an upper bound we have
\begin{equation}\label{eq:project}
                  cg+df\ge d(c-1+cr).
\end{equation}
Then some integer \(t\) satisfies all the conditions of
Lemma~\ref{lem:split}.
\end{mylemma}
\begin{proof}
For each pair we have
\[
 \ce{-f/c}+r\le\frac{-f+c-1}{c}+r\le\frac{g}{d}.
\]
Thus the largest of the rounded lower bounds and the next \(r\)
integers satisfy all the inequalities. After the first piece the
ends of the interval have coefficients \(1\) and \(-1\) in \(t\).
The starting label of each of the next \(b-1\) pieces has coefficient
\(0\) or \(-2\), since it is a suffix sum. Hence its distance from
the chosen end has nonzero coefficient. Each odd length \(a_i\)
excludes at most one value of \(t\) by \(a_i=4d_i+1\).
The first width is even. At least one of the \(r+1\) choices remains.
\end{proof}

When \(t\) is left open we use Lemma~\ref{lem:project} to prove
its existence. When \(t\) is prescribed we apply Lemma~\ref{lem:split}
directly, checking the start conditions, including the exceptions,
at that value.

\subsection{Two legs}\label{sec:pair}

We recall two other ways of dividing legs into pieces. An
\emph{offset-\(s\) labeling} of \(S(c,e)\) has hub label \(0\),
uses \([s+1,s+c+e]\) on the other vertices and has differences
\([1,c+e]\). If \(C\) is supplied with cut \(s\), raise its labels
above \(s\) by \(c+e\). This leaves exactly the labels and differences
of the offset labeling free, so \((C,c,e)\) is hub-zero.

Here are the tests we use from~\cite[Lemmas 5.2 and 5.3]{Eleven}.
Put \(h_x=\fl{x/2}\), \(g_x=\ce{x/2}\). For \(c\le e\) either of
the following sets of conditions suffices for an offset-\(s\) labeling.
\begin{enumerate}
\item For the construction in three pieces take \(c\ge6\), with
\(c\ge11\) if \(c\) is odd, and require
\[
 4s\le e+h_c-3,\qquad s\le e-2h_c-3g_c-7.
\]
\item For the construction in four pieces put \(w=1\) if \(e\)
is even and \(w=2\) otherwise. Require
\begin{align*}
 4s&\le c+e-6, &s&\ge c+e-3g_e+9w-1,\\
 2s&\le2c+2e-3g_e-20, &s&\ge e+9h_e-6g_e-8c+18w+36.
\end{align*}
\end{enumerate}
In the first construction the longer leg is interrupted once.
In the second each of the two legs is interrupted once. We use only
the inequalities above from the two constructions.

\section{Selecting eight or nine legs}\label{sec:finite}

We need to choose eight legs out of eleven, or nine out of twelve.
The lengths may repeat. In either case we first make a table of lists
for which we have a hub-zero labeling. The following observation allows
us to do the computation on the shorter lists.

\begin{mylemma}\label{lem:deletion}
Let \(\mathcal G\) be a collection of lists of \(k\) lengths. A list of
\(j+1\) lengths, \(j\ge k\), contains no member of \(\mathcal G\) if
and only if none of its one-entry deletions contains a member of
\(\mathcal G\).
\end{mylemma}
\begin{proof}
If \(k\) entries give a member of \(\mathcal G\), we may delete one
of the other entries. Conversely, a sublist of a deletion is a sublist
of the original list.
\end{proof}

We sort each list. To obtain the lists of length \(j+1\) which contain
no member of \(\mathcal G\), append an entry at least as large as the
last to each such list of length \(j\). Deleting the appended entry
gives the list we started with. We test the other deletions by looking
them up in the preceding table. Deleting equal entries gives the same
list, so one test suffices for them.

\subsection{Lengths from two to twelve}\label{sec:short}

\begin{myproposition}[computer-assisted]\label{prop:short}
Every list of eight or nine lengths from \(2\) to \(12\) is hub-zero.
There is a collection \(\mathcal F\) of \(926\) supplied quadruples in
this range such that every list of twelve lengths in the same range
containing no member of \(\mathcal F\) is hub-zero.
\end{myproposition}

There are \(\binom{18}{8}=43\,758\) sorted lists of eight lengths
and \(\binom{19}{9}=92\,378\) of nine. For eight legs we use
Lemma~\ref{lem:bands} and explicit labelings. For nine legs we have
a labeling for each list. To check a labeling, we start from \(0\)
on each leg and read the labels outwards. The positive labels and the
differences must both be permutations of \(1,\dots,|L|\).

For each member of \(\mathcal F\) we also check that every edge crosses
the cut. Of the \(\binom{14}{4}=1001\) quadruples, \(75\) are absent
from \(\mathcal F\). By Lemma~\ref{lem:deletion} the numbers of lists
containing none of the \(926\) quadruples are
\[
\begin{array}{c@{\qquad}rrrrrrrrr}
\text{number of legs}&4&5&6&7&8&9&10&11&12\\
\hline
\text{number of lists}&75&103&136&174&217&265&318&376&439.
\end{array}
\]
We have hub-zero labelings for the \(439\) lists in the last column.
Thus of the \(646\,646\) twelve-leg lists, \(646\,207\) are settled by
a supplied quadruple and a hub-zero eight, and \(439\) by a labeling
of the whole spider.

\subsection{Leaving out three legs}

\begin{myproposition}[computer-assisted]\label{prop:selection}
The following two selections are possible.
\begin{enumerate}
\item From any eleven lengths in \([2,30]\) we can choose eight
forming a hub-zero list.
\item From any twelve lengths in \([2,24]\) we can choose nine
forming a hub-zero list.
\end{enumerate}
\end{myproposition}

Let \(k=8\) in (1) and \(k=9\) in (2). For lengths in \([2,d]\) we
start with the \(\binom{d+k-2}{k}\) sorted lists of length \(k\).
We try supplied groups \(C\) of one to four legs, using the results
of Sato~\cite[Theorems 3.1--3.3]{Sato} and, for nine legs, the table \(\mathcal F\).
For the other legs we use Lemma~\ref{lem:bands}. We also use the
labelings of Section~\ref{sec:short} and a table of explicit labelings
of eight legs.

A list is put in \(\mathcal G\) as soon as we have a hub-zero labeling
for it. There is no need to try all orders of the legs in
Lemma~\ref{lem:bands}. If we stop without finding a labeling,
we leave the list out of \(\mathcal G\) and keep it for the next step
of Lemma~\ref{lem:deletion}. Table~\ref{tab:select} gives the counts.

\begin{samepage}
\begin{myexample}\label{ex:four}
Consider \((4^7,25)\), one of the lists discussed at the end of
\cite{Eleven}. Here is the labeling in the table. On each leg we
give the labels from the neighbor of the hub outwards, omitting the
hub label \(0\). On the seven legs of length four they are
\[
\begin{array}{rrrr@{\qquad}rrrr@{\qquad}rrrr@{\qquad}rrrr}
53&2&51&1&48&11&32&29&47&3&45&6&46&13&39&16\\
43&5&33&27&34&35&18&40&24&4&36&26&&&&
\end{array}
\]
and on the leg of length \(25\) they are
\begin{align*}
 &52,7,42,38,25,20,50,21,19,28,9,49,8,\\[-2pt]
 &44,17,31,15,30,37,12,23,41,10,22,14.
\end{align*}
Both the labels and the differences are \(1,\dots,53\). This one
labeling suffices for all lists \((4^7,25,a,b,c,d)\) with
\(2\le a\le b\le c\le d\) and \(d\ge13\).
\end{myexample}
\end{samepage}

\begin{table}[htbp]
\centering
\caption{Selection of \(k\) legs of lengths at most \(d\). The last
four columns count the sorted lists of the indicated sizes that contain
no member of the initial collection \(\mathcal G\).}
\label{tab:select}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
\(k\)&\(d\)&Lists of size \(k\)&\(k\)&\(k+1\)&\(k+2\)&\(k+3\)\\
\midrule
8&30&\(30\,260\,340\)&\(537\,659\)&\(166\,540\)&\(22\,755\)&0\\
9&24&\(20\,160\,075\)&\(107\,991\)&\(7\,092\)&163&4\\
\bottomrule
\end{tabular}
\end{table}

The zero in the first row proves (1). In the second row there are
\(\binom{34}{12}=548\,354\,040\) sorted lists of size twelve. For
all but four we already have the required nine. The four lists are
\[
 (2^8,14^2,18,22),\quad (2^8,15,18,20,24),\quad
 (2^8,17^2,21,24),\quad (4^8,22^4).
\]
For the first two take \((2^8,18)\), for the third \((2^8,17)\)
and for the last \((4^8,22)\). We have explicit hub-zero labelings
for these three lists of nine lengths. This proves (2).

\subsection{The remaining lists}\label{sec:reduction}

Suppose there are \(n=12\) or \(13\) legs of length at least two. Write
\(L=(\ell_1,\dots,\ell_n)\) for their lengths in increasing order,
allowing equality. Put \(k=n-4\), \(b_{12}=30\) and \(b_{13}=24\).
By Lemma~\ref{lem:glue} it suffices to prove~\eqref{eq:split} for \(L\).

Suppose first that \(\ell_n\le12\). If \(L\) contains a member of
\(\mathcal F\), the remaining \(k\) legs are hub-zero by
Proposition~\ref{prop:short}. If it contains none and \(n=12\),
the same proposition gives a hub-zero labeling of \(L\) itself.
If it contains none and \(n=13\), delete one leg. The remaining
twelve still contain no member of \(\mathcal F\), so they are
hub-zero. The deleted leg of length \(a\) is supplied by the
alternating labeling \(0,a,1,a-1,2,\dots\).

Now let \(\ell_n\ge13\). If \(\ell_k\le12\), take the first \(k\)
legs. They are hub-zero by Proposition~\ref{prop:short} and the
last four are supplied. If \(\ell_k\ge13\) and
\(\ell_{n-1}\le b_n\), apply Proposition~\ref{prop:selection}
to the first \(n-1\) legs. The three unused legs together with the
longest leg are supplied. It remains to prove~\eqref{eq:split} under the following conditions.
\begin{equation}\label{eq:remaining}
\begin{array}{c@{\qquad}c@{\qquad}c}
 n&\text{fifth longest leg}&\text{second longest leg}\\
 \hline
 12&\ell_8\ge13&\ell_{11}\ge31\\
 13&\ell_9\ge13&\ell_{12}\ge25
\end{array}
\end{equation}

\section{Five supplied legs}\label{sec:five}

We prove Theorem~\ref{th:five}. We first give a way to extend one
leg of a supplied spider. If the four shortest legs have length
at most \(12\), this and a table of labelings suffice. For the other
lists we adapt the grid construction of Sato~\cite[Section~5]{Sato}
to five legs. We describe the parts of the construction that can
be repeated and give the reduction to a finite verification.

\subsection{Extending a leg}

Let \(A\) be supplied and fix a supplied labeling with cut \(K\).
Let \(o=o(A)\) be the number of odd lengths in \(A\). Then
\(|A|=2K+o\). At a leaf with label \(x\), or at the hub if we are
starting a new leg, define the \emph{rank} \(r\) by
\[
 r=\begin{cases}
 K-x&\text{if }x\le K,\\
 x-K-1&\text{if }x>K.
 \end{cases}
\]

\begin{mylemma}\label{lem:extend}
We can extend the path at this vertex by \(t\) edges, preserving
supply, if
\begin{equation}\label{eq:extend}
 2r<t,\qquad r=0\ \text{or}\ t\ne4r+1.
\end{equation}
If \(K>o\), we can add a new leg of any length at least \(2K+1\).
\end{mylemma}
\begin{proof}
Add \(t\) to each label above the cut. The old differences increase
by \(t\). If \(x\le K\), start the new path at \(x+t\), at distance
\(r\) from the high end of \([K+1,K+t]\). If \(x>K\), the old
vertex now has label \(x+t\). Start at \(x\), at distance \(r\)
from the low end. In either case the first difference is \(t\).
By Theorem~\ref{th:paths} the \(t\) new vertices can be labeled
alternately from the two blocks of the interval, starting in a
block of size \(\ce{t/2}\). The remaining differences are
\(1,\dots,t-1\). Moving the cut to the top of the lower block
gives the assertion.

At the hub \(r=K\). For the possible exception \(t=4K+1\), first
add a leg of length one and label its end \(|A|+1\). The cut is
unchanged and the rank of the new end is \(K+o\). Since
\(2(K+o)<4K\), we can extend this leg by \(4K\) edges.
\end{proof}

Suppose \(2\le a\le b\le c\le d\le12\). Every member of the
collection \(\mathcal F\) of Proposition~\ref{prop:short} satisfies
\(K>o\), as checked from its four lengths. For such a quadruple
it remains to test only \(21\le n\le2K\). We have \(7\,781\)
supplied labelings of lists \((a,b,c,d,p)\). For each we check the
labels, differences and cut as before, and compute \(r\) at the
end of the fifth leg. The labeling applies if \(n=p\) or if
\(t=n-p\) satisfies~\eqref{eq:extend}. For a quadruple outside
\(\mathcal F\) we check that it has at least one such labeling and
test \(n\) from \(21\) through the largest \(p+4r+2\) among its
labelings. Beyond this bound every one of them extends. These tests
cover all \(1001\) quadruples.

\subsection{The rectangular array}

For the rest of the proof \(d\ge13\). We use rows \(0,\dots,U\)
and columns \(0,\dots,V\) as vertices. A cell \((i,j)\) represents
an edge from row \(i\) to column \(j\). In the completed spider put
\(m=U+V+1\) and label row \(i\) by \(i\), column \(j\) by \(m-j\).
Then the difference of the edge in cell \((i,j)\) is \(m-i-j\).
Thus we have a supplied labeling with cut \(U\) if the edges form
the required spider with hub at row \(0\) and their cell sums
\(i+j\) are \(0,\dots,m-1\), each once.

During the construction some legs are complete. There are also
\(q+1\) paths from the hub and \(q\) paths from distinct leaves,
each with one end available for extension. A path from a leaf may
be an isolated vertex. The paths meet only at the hub and all
vertices of the current array occur. We require that the cell sums
used so far be
\begin{equation}\label{eq:grid}
           0,\dots,E-1,\qquad E=U+V+1-q.
\end{equation}
Record the \(2q+1\) available ends in order, giving for a row \(i\)
the coordinate \(i-U\), and for a column \(j\) the coordinate \(j-V\),
together with the indication of row or column. Call this list the
\emph{profile}. For each end we keep the length of the path and
whether it starts at the hub or at a leaf.

\medskip
\noindent\textbf{The initial array.}
Put \(q=4\), \(U=4\), \(V=4+p\), \(0\le p\le4\). Choose \(p\)
distinct numbers \(r_0,\dots,r_{p-1}\) in \([1,4]\) so that the
numbers \(i+r_i\) are distinct. Join the hub to every column
except the \(p\) columns \(i+r_i\), and add the cells \((r_i,i)\)
for \(0\le i<p\). This replaces each omitted cell sum by the same
sum. There are five edges at the hub. Each column \(i<p\) now
has one edge to \(r_i\) and possibly one to the hub. The available
ends are precisely rows \(1,\dots,4\) and columns \(p,\dots,4+p\).
Five of these ends belong to paths from the hub and the other four
to paths from leaves. The sums are \(0,\dots,4+p\), as required.

\medskip
\noindent\textbf{Adding a part.}
A part increases \(U,V\) by \(u,v\) and changes \(q\) to \(q'\).
In coordinates relative to the old maxima, only the available
ends and the new rows \(1,\dots,u\) and columns \(1,\dots,v\)
may occur. The part is specified by giving the row of its cell
for each of the successive local sums
\begin{equation}\label{eq:sums}
                   1-q,\ 2-q,\dots,u+v-q'.
\end{equation}
The column is determined by subtraction. Translation adds \(U+V\)
to each sum. Consequently the first new sum is \(E\) and the last
is \(U+u+V+v-q'\), as in~\eqref{eq:grid}.

A part can extend a path to an available end of the new array or
join two paths, one from the hub and one from a leaf, completing a
leg. An end may also stay in place. We check the paths by tracing
the listed edges from each old end. Each new end must be reached
once, every new vertex must occur, and no other component is
allowed. This also gives the increase in each path length. When
the resulting profile has rows and columns interchanged, we
transpose all subsequent instructions. This preserves the local
sums and does not change any edge already drawn.

\begin{myexample}\label{ex:repeat}
Take \(p=0\). There are four isolated rows and the five columns
joined to the hub. Add five rows and four columns. In local
coordinates take the nine cells
\[
  (1,-4),\ (-3,1),\ (2,-3),\ (-2,2),\ (3,-2),\
  (-1,3),\ (4,-1),\ (0,4),\ (5,0).
\]
Their sums are \(-3,-2,\dots,5\). Each path gains one edge.
The new ends are the five new rows and the four new columns.
Measured from the new maxima, they give the original profile with
rows and columns interchanged (Figure~\ref{fig:array}). We can
therefore repeat this step as often as we wish.
\end{myexample}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.51cm,y=-0.42cm,font=\footnotesize]
 \foreach \i in {0,...,9} {\node at (-.72,\i) {\(\i\)};}
 \foreach \j in {0,...,8} {\node at (\j,-.92) {\(\j\)};}
 \foreach \x in {0,...,4} {
  \fill[black!14] (\x-.5,-.5) rectangle (\x+.5,.5);
  \node at (\x,0) {\(\x\)};
  \node at (\x,5+\x) {\(\the\numexpr5+2*\x\relax\)};}
 \foreach \x in {1,...,4} {
  \node at (4+\x,\x) {\(\the\numexpr4+2*\x\relax\)};}
 \foreach \i in {0,...,10} {\draw[black!50,thin] (-.5,\i-.5)--(8.5,\i-.5);}
 \foreach \j in {0,...,9} {\draw[black!50,thin] (\j-.5,-.5)--(\j-.5,9.5);}
 \draw[thick] (-.5,-.5) rectangle (4.5,4.5);
 \begin{scope}[xshift=6.7cm,yshift=-1.85cm,x=1cm,y=-.58cm,
   dot/.style={circle,draw,fill=white,inner sep=0pt,minimum size=4.8mm}]
 \node[dot,fill=black!14] (h) at (0,0) {\(r_0\)};
 \foreach \i in {0,...,4} {
  \node[dot] (c\i) at (1.45,\i-2) {\(c_{\i}\)};
  \node[dot] (r\i) at (2.9,\i-2) {\(r_{\the\numexpr5+\i\relax}\)};
  \draw (h)--(c\i); \draw[thick] (c\i)--(r\i);}
 \foreach \i in {1,...,4} {
  \node[dot] (f\i) at (4.4,\i-2.5) {\(r_{\i}\)};
  \node[dot] (g\i) at (5.85,\i-2.5) {\(c_{\the\numexpr4+\i\relax}\)};
  \draw[thick] (f\i)--(g\i);}
 \end{scope}
\end{tikzpicture}
\caption{One repetition in Example~\ref{ex:repeat}. On the left the
entries are the cell sums and the square marks the original array.
On the right \(r_i,c_j\) denote rows and columns. The nine new
edges are drawn thick.}
\label{fig:array}
\end{figure}

\subsection{Repetitions and lengths}

A repeatable part returns to the same ordered profile, possibly
transposed, and extends each available path by the same number
\(h\) of edges. A family consists of an initial array, repeatable
parts with specified numbers of repetitions, and parts that decrease
\(q\) until \(q=0\). We record the first four legs in the order
in which they are completed, sorting those completed at the same
step. The fifth is the remaining path from the hub.

\newpage
\begin{mylemma}\label{lem:repeat}
Suppose a family gives lengths \((a,b,c,d,p)\) with the first four
in increasing order, allowing equality. At any stage \(q\) visited
by the family, an extra repetition of the indicated part adds the
corresponding row of the following table to the lengths.
\begin{center}
\begin{tabular}{@{}rr@{\qquad}rrrrr@{}}
\toprule
 \(q\)&\(h\)&\(a\)&\(b\)&\(c\)&\(d\)&\(p\)\\
\midrule
 4&1&2&2&2&2&1\\
 3&4&0&8&8&8&4\\
 2&4&0&0&8&8&4\\
 1&8&0&0&0&16&8\\
\bottomrule
\end{tabular}
\end{center}
Any nonnegative numbers of such additions are possible simultaneously.
If the last end has coordinate \(-10\), the fifth leg can then be
extended by \(t\) edges for \(t=0\) or for \(t\ge21\), \(t\ne41\).
\end{mylemma}
\begin{proof}
At stage \(q\), exactly \(4-q\) legs are complete. Each of the next
\(q\) legs will consist of a path from the hub and one from a leaf
together with their joining path. It gains \(2h\) edges. The last
leg gains \(h\). The profile is unchanged up to transposition,
so the same subsequent instructions apply. This proves the assertion
by induction on the number of repetitions. If the last end is a row,
its label is \(U-10\). If it is a column, its label is \(U+11\).
In both cases \(r=10\) in Lemma~\ref{lem:extend}.
\end{proof}

\subsection{Reduction to a finite set}\label{sec:terminal}

For a target \((a,b,c,d,n)\) with \(d\ge13\) put \(D=n-\fl{d/2}\).
This is unchanged by the four rows of Lemma~\ref{lem:repeat}.
Read the following tests from top to bottom. Subtract the first
applicable row from the target and start again. Stop when no row
applies.
\[
\begin{array}{c@{\quad}l}
 q&\text{conditions for subtraction}\\ \hline
 4 &a\ge4,\quad d\ge15,\quad n\ge22\\
 3 &D\ge19,\quad d\ge21,\quad n\ge33,\quad b-a\ge11\\
 2 &D\ge19,\quad d\ge21,\quad n\ge33,\quad c-b\ge9\\
 1 &D\ge19,\quad d\ge29,\quad n\ge37,\quad d-c\ge16
\end{array}
\]

\begin{mylemma}\label{lem:terminal}
The subtractions preserve \(2\le a\le b\le c\le d\le n\),
\(d\ge13\) and \(n\ge21\). At termination \(d\le36\).
To reverse the subtractions it suffices to have a family for the
terminal list, allowing a final extension, which visits stage \(4\)
and satisfies the following condition. If
\[
             a\le3,\qquad n\ge29,\qquad D\ge19,
\]
it visits stage \(1\), also stage \(2\) if \(c-b\ge1\), and
stage \(3\) if \(b-a\ge3\).
\end{mylemma}
\begin{proof}
The bounds and order follow by subtraction in each row. In particular
\(d\) decreases more than \(n\). If a terminal list had \(d\ge37\),
then \(n\ge37\) and \(D\ge\ce{d/2}\ge19\). Failure of the four
tests would give
\[
 a\le3,\quad b-a\le10,\quad c-b\le8,\quad d-c\le15.
\]
Adding gives \(d\le36\), a contradiction.

If a row other than the first is used, the first test has failed
although \(d\ge21\) and \(n\ge33\). Thus \(a\le3\) from then on.
Each such subtraction leaves \(n\ge29\) and \(D\ge19\).
Only the row \(q=3\) changes \(b-a\), and its last use leaves this
gap at least \(3\). Likewise the last use of \(q=2\) leaves
\(c-b\ge1\). Hence every required stage is present. Insert the
corresponding numbers of repetitions before making the final
extension. By Lemma~\ref{lem:repeat} the length to be added at the
end is unchanged.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:five}]
For \(13\le d\le36\) enumerate the sorted triples
\(2\le a\le b\le c\le d\). For each quadruple, test \(n\) starting
at \(\max(21,d)\). As soon as any subtraction is possible it remains
possible for all larger \(n\). For a terminal list look up a family
with the first four lengths \(a,b,c,d\) and the stages required by
Lemma~\ref{lem:terminal}. If its fifth length is \(p\), check that
\(n-p\) is allowed in Lemma~\ref{lem:repeat}. For \(n\ge106\) the
subtraction and stage tests are constant for fixed \(a,b,c,d\).
At \(106\) we require \(p\le63\). Then \(n-p\ge43\) throughout
this range.

There is one further option when \(D<19\). Only the first row
could have been subtracted. Its possible preimages are
\[
 (a+2j,b+2j,c+2j,d+2j,n+j),\qquad 0\le j\le n-d,
\]
since the fourth entry cannot exceed the fifth. We accept such a
terminal list also if there is an explicit supplied labeling for
every one of these preimages, including \(j=0\).

The computation uses \(160\) profiles, \(8\,797\) parts decreasing
\(q\), and \(101\,379\) families. For each profile with \(q>0\)
we check the repeatable part by tracing its paths in order and
checking the value of \(h\). For each family we check the joins,
the four completed lengths, and the final coordinate \(-10\).
There are \(402\,436\) terminal lists through \(105\) and
\(4\,258\) quadruples requiring the test at \(106\).
The explicit option is used for \(24\) of the terminal lists
and requires \(91\) labelings. All the tests succeed.
Lemma~\ref{lem:terminal} proves the assertion for \(d\ge13\).
The case \(d\le12\) was settled at the start of this section.

Finally consider \(S(2,2,2,2,20)\). In a supplied labeling the cut
would be \(14\), and all five leaves would be below or at the cut.
Let \(F\) be the sum of their labels. Summing the differences by
vertex degrees as in~\cite[Proposition~3.4]{Sato} gives
\[
 406=\sum_{i=1}^{28}i
     =2\sum_{i=15}^{28}i-2\sum_{i=1}^{14}i+F=392+F.
\]
This gives \(F=14\) although five distinct positive labels have sum
at least \(15\). Thus the bound in Theorem~\ref{th:five} is sharp.
\end{proof}

\section{Other choices of the two groups}\label{sec:groups}

Throughout this section the lengths are in increasing order and
satisfy~\eqref{eq:remaining}. In the usual construction we divide the
legs into lists \(A,C,J\). Both \(A\) and \(C\) are supplied. We
use \(C\) and the legs of \(J\) to make a hub-zero list by
Section~\ref{sec:bands}. This proves~\eqref{eq:split} with groups
\(A\) and \((C,J)\). We first specify the tests for supply, and then
give the cases in which we choose the groups in a different way.

\subsection{Tests for supply}\label{sec:tests}

A single length is supplied. For two, three or four lengths, all
at least two, we use the following results of Sato
\cite[Theorems 3.1--3.3]{Sato}.
\begin{enumerate}
\item Every pair other than \((2,2)\) is supplied.
\item A sorted triple is supplied if it is outside the list
\[
 222,\ 223,\ 224,\ 226,\ 233,\ 244,\ 333,\ 344,\ 444,\ 445,\ 446,
\]
where the three digits give the lengths.
\item A quadruple is supplied if its largest entry is at least \(13\).
\end{enumerate}
For smaller quadruples we use \(\mathcal F\). Every quadruple
accepted in this way has \(K>o\). This was checked for
\(\mathcal F\), and in (3) we have \(K\ge9\) and \(o\le4\).
Theorem~\ref{th:five} gives the same strict inequality for five
legs with largest length at least \(21\), since then \(K\ge14\).
In the twelve-leg calculation we used only the case where the
four shortest of the five have length at most \(12\).

\newpage
\begin{mylemma}[computer-assisted]\label{lem:six}
For \(2\le a_1\le\dots\le a_5\le12\) and \(x\ge96\), the list
\((a_1,\dots,a_5,x)\) is supplied.
\end{mylemma}
\begin{proof}
We check \(2\,528\) supplied labelings on five legs and \(552\)
on six. For a list of five from the table we have \(K\le30\).
If \(K>o\) add the sixth leg by Lemma~\ref{lem:extend}.
Otherwise all five lengths are \(3\), since for \(a\ge2\) we
have \(\fl{a/2}\ge a\bmod 2\) with equality only at \(3\).
Here \(4K+1=21<96\), so direct extension at the hub suffices.

On each of the six-leg labelings try each leg in turn, retaining
the other five if they lie in \([2,12]\). For a leg of length \(p\)
and end of rank \(r\) test \(x=p\) or~\eqref{eq:extend} with
\(t=x-p\). Equal lengths may have different ranks. Every labeling
tested has at most \(120\) edges, so \(p+4r+1\le601\).
The computation checks \(96\le x\le602\) for each of the
\(\binom{15}{5}=3003\) quintuples. A construction covering \(602\)
covers every larger length as well.
\end{proof}

Thus all accepted groups of four or more legs have \(K>o\).
We can repeatedly add \(x\ge2K+1\) by Lemma~\ref{lem:extend},
since each addition increases \(K\) by at least one and \(o\)
by at most one. This applies to both \(A\) and \(C\).

\subsection{Many short legs}\label{sec:special}

If the first \(n-6\) lengths are \(2\), take these legs and any two
of the other six. A list with at most two lengths exceeding two
is hub-zero by Shan and Zhong~\cite[Theorem~4]{ShanZhong} and
Masangkay~\cite[Main Theorem (a)]{Masangkay}. The four remaining
legs are supplied, since at least five of the last six lengths
are at least \(13\).

A second choice is possible when \(\ell_{n-6}\le5\). Take the first
\(n-6\) and two more so that at most one selected length is odd,
if this is possible. Divide the selected lengths by two, rounding
down. At most two of the resulting lengths exceed two, so we again
have a hub-zero labeling. By Sato's doubling construction
\cite[Section~2]{Sato} we may double all the lengths and increase
any one of them by one, keeping the hub label \(0\). This restores
the selected lengths. Again the other four are supplied.

For twelve legs we also use individual hub-zero labelings on
prescribed sets of eight indices, checking that the remaining
four include a length at least \(13\). In particular we use
\begin{equation}\label{eq:seven}
               \ell_7\le12,\qquad 13\le\ell_8\le20.
\end{equation}
There are \(8\binom{17}{7}=155\,584\) possible first eight lengths.
Lemma~\ref{lem:bands}, with at most two numbered legs, gives
\(154\,182\) of them. Explicit labelings give the remaining \(1\,402\).

For thirteen legs fix the parities of the first nine lengths.
Start at \(2\) or \(3\) and increase by zero or one at each
step through the eighth length, respecting parity. Take \(13\)
or \(14\) for the ninth. These are the minima in~\eqref{eq:remaining}.
There is an explicit hub-zero labeling for each of the \(512\)
lists. It suffices to test equality to the minima at positions
eight and nine. Any increase at an earlier position is by at
least two and propagates through the eighth.

\subsection{Choosing among the longest legs}\label{sec:long}

We use two selection results of Sato~\cite[Section~4, (S1) and (S2)]{Sato}.
Suppose a supplied list has cut \(s\) and \(o\) odd lengths.
\begin{enumerate}
\item If \(s>o\), \(s<u\le v\le w\) and \(u\ge4o-3\), we can
add two of \(u,v,w\) to the list to obtain a hub-zero list.
\item If \(1\le s<u\le v\le w\le z\le2s+2\), we can add three
of \(u,v,w,z\) to obtain a hub-zero list.
\end{enumerate}

\begin{mylemma}\label{lem:choices}
Suppose \(n=12\). Each of the following conditions implies
\eqref{eq:split}.
\begin{enumerate}
\item \(\ell_5\le12\) and \(\ell_9\ge96\).
\item Let \(A\) consist of the first four lengths, \(C\) of the
next four, and write \(u,v,w,z\) for the last four. Put
\(k=K(A)\), \(s=K(C)\). Suppose that \(s<u\), that
\[
 (\ell_4\le12\ \text{and}\ u\ge21)
 \quad\text{or}\quad
 (\ell_4\ge13\ \text{and}\ u\ge2k+1),
\]
and that
\[
                    z\le2s+2\quad\text{or}\quad
                    z\ge2k+2\fl{w/2}+1.
\]
\end{enumerate}
\end{mylemma}
\begin{proof}
In (1), take the first five legs and the ninth. They are supplied
by Lemma~\ref{lem:six}. Their cut satisfies
\[
              6<s\le30+\fl{\ell_9/2}<\ell_9\le\ell_{10}.
\]
There are at most six odd lengths and \(\ell_{10}\ge96\).
We may add two of the last three legs by (S1). The other four
legs include the unused long leg and are supplied.

In (2), \(C\) is supplied since \(\ell_8\ge13\). Each of the last
four lengths can serve as a fifth length on \(A\), in the first
case by Theorem~\ref{th:five} and in the second by
Lemma~\ref{lem:extend}. If \(z\le2s+2\), use (S2) on \(C\)
and put the unused leg on \(A\). Otherwise use (S1) on \(C\)
with \(u,v,w\). Indeed \(s>o(C)\), \(o(C)\le4\) and \(u\ge13\)
since \(u\ge21\) or \(u\ge2k+1\) with \(k\ge9\).
Put the unused leg on \(A\). Its new cut is at most
\(k+\fl{w/2}\) and exceeds the number of odd lengths. We can
therefore add \(z\) to this group by Lemma~\ref{lem:extend}.
\end{proof}

\section{The covering by linear inequalities}\label{sec:cover}

\subsection{Parity vectors}
Write \(\ell_i=2h_i+p_i\) and fix \(p\in\{0,1\}^n\). The lists in
\eqref{eq:remaining} with these parities correspond to the integer solutions of
\begin{equation}\label{eq:domain}
\begin{aligned}
 h_1&\ge1, & h_{i+1}-h_i&\ge [p_i>p_{i+1}]\qquad (1\le i<n),\\
 h_{n-4}&\ge7-p_{n-4}, & h_{n-1}&\ge (b_n+2)/2-p_{n-1}.
\end{aligned}
\end{equation}
The bracket is \(1\) when an odd length precedes an even one and
\(0\) otherwise. In the first case \(\ell_i\le\ell_{i+1}\) requires
\(h_i<h_{i+1}\). In the other three cases \(h_i\le h_{i+1}\) suffices.
The last inequality uses the fact that \(b_n\) is even. There is no
upper bound on the lengths.

\subsection{From a rule to inequalities}\label{sec:rules}

For a fixed parity vector, a rule specifies the positions of the
legs to be used in a construction. For instance, for
Lemma~\ref{lem:bands} we give the sets of indices of \(A,C\),
the order of \(J\), the numbers of the legs whose first edge is
assigned in advance, the permutation and the choices of ends.
The first two sets and the ordered list must partition the \(n\)
indices. Each of \(A,C\) must pass a supply test. For a table of
short supplied lists one may exclude each missing tuple by requiring
at least one of its entries to differ. For a quadruple beyond the
table, the largest length is at least \(13\), so the same test works.

Since the parities of the widths \(w_i\) are fixed,
\(\fl{w_i/2}\) and \(\ce{w_i/2}\) are affine functions of the
\(h_i\). It follows by induction that the ends of the free interval
and the starting distances are affine as well. For example, the
exception \(w_i\ne4d_i+1\) is expressed by
\[
           w_i\le4d_i\qquad\text{or}\qquad w_i\ge4d_i+2.
\]
The rule with an unspecified \(t\) uses~\eqref{eq:project} and
therefore introduces no extra variable. Thus each rule gives a
Boolean combination of integral affine inequalities. We write
\(C_R(h)\) for this sufficient condition for rule \(R\).

\begin{myexample}\label{ex:case}
One of the last cases for twelve legs had parity vector
\(111110101111\). Consider the list
\[
    19,\ 33,\ 95,\ 109,\ 109,\ 110,\ 115,\ 150,\
    219,\ 293,\ 813,\ 813.
\]
Choose the groups by their indices, starting at \(1\).
\[
 A=(1,4,5,6),\qquad C=(3,7,9,10,11),\qquad J=(8,2,12).
\]
The quadruple \(A\) is supplied. So are the first four legs of
\(C\), with cut \(359\). The next length \(813\) exceeds twice
this cut. Thus \(C\) is supplied with cut \(s=765\).

Use no numbered legs and measure each distance from the low end. Take the suffix sums in reverse order.
Writing \(a=\ell_8,\ b=\ell_2,\ c=\ell_{12}\), the three distances
are
\begin{align*}
 d_1&=c-s-1,\\
 d_2&=b+c-s-1-\ce{a/2},\\
 d_3&=a+b+c-s-1-\ce{a/2}-\ce{b/2}.
\end{align*}
For the list above they are \(47,5,138\). The widths are
\(150,33,813\), so the tests hold. For the whole case the checker
uses the three formulas, the tests for supply,~\eqref{eq:start}
for \(a,b\), and \(0\le d_3<c\). This single rule sufficed on the
last outstanding branch for this parity vector.
\end{myexample}

\subsection{Checking a covering}\label{sec:reader}

For each parity vector we start from~\eqref{eq:domain}, with
additional inequalities only when explicitly indicated. At a node
of the tree we may choose any integral affine form \(f\) and pass
to two children by adjoining, respectively,
\begin{equation}\label{eq:branch}
                  f\ge0,\qquad -1-f\ge0.
\end{equation}
These alternatives are disjoint and exhaust the integer points.
At a leaf \(P\) we give a list of rules \(R_1,\dots,R_j\). The
assertion to be checked is that the system
\begin{equation}\label{eq:leaf}
   h\in P,\qquad
   \neg C_{R_1}(h),\dots,\neg C_{R_j}(h)
\end{equation}
has no integer solution. An empty list requires \(P\) itself to
have no integer point. There can be several rules at a leaf, and
different points of \(P\) can use different rules.

\begin{mylemma}\label{lem:reader}
The following operations suffice to certify a leaf whenever their
application ends in a contradiction on every branch.
\begin{enumerate}
\item Expand the failure of a rule. For a conjunction consider
each possible failed conjunct. For a disjunction require every
disjunct to fail. The failure of \(f\ge0\) is \(-1-f\ge0\).
\item Take a nonnegative integral linear combination of inequalities
already obtained. If the result is
\(\sum b_i h_i+c\ge0\) and \(d>0\) divides each \(b_i\), adjoin
\[
              \sum_i (b_i/d)h_i+\fl{c/d}\ge0 .
\]
\item Divide into \(h_i\le k\) and \(h_i\ge k+1\) for an integer \(k\).
\end{enumerate}
Here a contradiction is a nonnegative combination in which all
variable coefficients vanish and the constant is negative.
\end{mylemma}
\begin{proof}
Any integer solution of~\eqref{eq:leaf} would survive in at least
one branch of (1) or (3). In (2) the sum of the variable terms
after division is an integer. Rounding the constant down therefore
preserves the inequality on integer points. The resulting solution
could not satisfy the final combination.
\end{proof}

A check of the tree starts with the root as its only pending node.
A division replaces one pending node by both children. A leaf is
removed upon verification of~\eqref{eq:leaf}. If no node remains,
induction up the tree proves that the rules cover the root.
We use this procedure first on four auxiliary problems.

\subsection{Eight or nine lengths of comparable size}\label{sec:windows}

\begin{myproposition}[computer-assisted]\label{prop:windows}
Let \(k=8\) or \(9\), and \(2\le x_1\le\dots\le x_j\).
\begin{enumerate}
\item If \(j=k\) and \(x_k\le2x_1\), the list is hub-zero.
\item If \(j=k+1\) and \(x_{k+1}\le3x_1\), some \(k\) entries
form a hub-zero list.
\end{enumerate}
\end{myproposition}
\begin{proof}
If \(x_k\le12\), take the first \(k\) entries by
Proposition~\ref{prop:short}. For \(x_k\ge13\) we check (1)
first. In (2) the first or the last \(k\) entries suffice by (1)
unless
\begin{equation}\label{eq:both}
       x_k\ge2x_1+1,\qquad x_{k+1}\ge2x_2+1.
\end{equation}

To use the same arithmetic program as for thirteen lengths,
append \(13-j\) copies of an even integer at least
\(\max(26,x_j)\). The resulting list satisfies~\eqref{eq:domain}
for \(n=13\). The program allows all sorted even entries in these
positions consistent with that domain. At the root we impose
\(x_k\ge13\) and the upper bound in (1) or (2), and in (2) also
\eqref{eq:both}. For example \(x_k\le2x_1\) gives the row
\[
                    4h_1-2h_k+2p_1-p_k\ge0.
\]

For each rule we require that the supplied group \(A\) have exactly
\(13-k\) entries and include all appended positions. The hub-zero
group \((C,J)\) then consists of exactly \(k\) of the original
entries. The construction of its labeling uses only these entries.
We take this labeling before gluing. This is why the calculation
proves an assertion about the original list.

Table~\ref{tab:windows} gives the results of checking the trees.
Every parity vector of the original \(j\) entries occurs, with
zeros appended. All leaves pass the arithmetic check and no
branch remains open.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Choosing \(k\) lengths among \(j\). The bound in the third
column is on \(x_j/x_1\). Rules are counted with repetitions.}
\label{tab:windows}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
\(k\)&\(j\)&Bound&Parity vectors&Leaves&Rules\\
\midrule
8&8&2&256&\(1\,775\)&\(11\,460\)\\
8&9&3&512&\(26\,886\)&\(47\,315\)\\
9&9&2&512&\(24\,193\)&\(51\,056\)\\
9&10&3&\(1\,024\)&\(613\,106\)&\(198\,407\)\\
\bottomrule
\end{tabular}
\end{table}

\begin{mycorollary}\label{cor:restrictions}
For \(n=13\) in~\eqref{eq:remaining}, the assertion~\eqref{eq:split}
holds unless all the following inequalities hold.
\begin{align}
  \ell_{i+8}&\ge2\ell_i+1 &&(1\le i\le4),\label{eq:nine}\\
  \ell_{i+9}&\ge3\ell_i+1 &&(1\le i\le3),\label{eq:ten}\\
  \ell_8&\ge13,\qquad
  \ell_{i+7}\ge2\ell_i+1 &&(1\le i\le5),\label{eq:eight}\\
  \ell_{i+8}&\ge3\ell_i+1 &&(1\le i\le4).\label{eq:eightnine}
\end{align}
\end{mycorollary}
\begin{proof}
Consider consecutive sublists of the first twelve lengths.
If any inequality in~\eqref{eq:nine} or~\eqref{eq:ten} fails,
Proposition~\ref{prop:windows} gives a hub-zero nine among nine
or ten consecutive entries. The remaining four contain
\(\ell_{13}\ge25\) and are supplied. Likewise a failure in
\eqref{eq:eight} or~\eqref{eq:eightnine} gives a hub-zero eight,
using also Proposition~\ref{prop:short} if \(\ell_8\le12\).
The remaining five contain \(\ell_{13}\) and are supplied by
Theorem~\ref{th:five}.
\end{proof}

The last two lines imply the first two by monotonicity of the
lengths. We have recorded all four lines since some parts of the
calculation use only the first line or the first two lines.

\section{Computer verification and proof of Theorem~\ref{th:main}}\label{sec:verification}

\begin{myproposition}[computer-assisted]\label{prop:final}
For \(n=12\) and \(n=13\), the rules of Sections~\ref{sec:bands}
and~\ref{sec:groups}, together with Corollary~\ref{cor:restrictions}
when \(n=13\), cover the integer points of~\eqref{eq:domain}
for every \(p\in\{0,1\}^n\).
\end{myproposition}

We give the verification of the proposition. There are two checks
at a leaf. First we must derive the correct inequalities from the
specified constructions. Then we must exclude the simultaneous
failure of those inequalities in the sense of~\eqref{eq:leaf}.

\subsection{The formulas and the arithmetic}

The input for a construction gives the indices of the legs and the
choices required by the corresponding lemma. In the usual division
\((A,C,J)\) the size of \(A\) is between four and six and that
of \(C\) between one and seven. We check the partition of the
indices, the rank and permutation conditions when present, and
the lengths and differences for a direct labeling.

The programs in C which find and check arithmetic proofs share
the code translating a construction into inequalities. For this
reason a separate program in Python derives the inequalities again
from the choices. For example, it obtains the left endpoint in
Lemma~\ref{lem:bands} by adding the widths already taken on the left,
and computes the distance from the right using the number of labels
still free. For Lemma~\ref{lem:project} it obtains each coefficient
of \(t\) by evaluating the expression at \(1\) and at \(0\) and
subtracting. It compares the resulting formulas in conjunctive
normal form. For a nonconstant inequality we divide by the greatest
common divisor of its variable coefficients and round the constant
down. The program also checks the rows defining the initial domain.

Some inequalities have a constant truth value on this domain.
Put \(u_1=h_1-1\) and
\(u_i=h_i-h_{i-1}-[p_{i-1}>p_i]\) for \(i>1\).
By~\eqref{eq:domain} all \(u_i\) are nonnegative. In an affine
form \(c+\sum_i b_i h_i\) the coefficient of \(u_j\) is
\(\sum_{i\ge j}b_i\). If these sums are all nonnegative, setting
the \(u_i\) to zero gives a lower bound. If all are nonpositive,
it gives an upper bound. For a single \(h_i\) we also use the last
two bounds in~\eqref{eq:domain}, propagated in increasing order.

The arithmetic proof for a leaf is a tree as in
Lemma~\ref{lem:reader}. A separate C program reads the alternatives
for a failed rule, the indices of the inequalities to combine, the
multipliers, the divisors and the integer divisions into cases.
It reconstructs the failure alternatives from the rule and requires
all of them. At a contradiction it checks cancellation of every
variable and strict negativity of the constant. At a rounding step
it checks divisibility of every variable coefficient. The sums use
signed \(128\)-bit integers. A combination has at most \(n+1\)
terms, each with multiplier less than \(2^{63}\) and coefficients
of absolute value at most \(200\,000\), so the sums fit. A time
limit or a failed attempt leaves a case open.

\subsection{Twelve legs}

There are \(4096\) parity vectors. The verification used
\(4\,107\,642\) rules counted with repetitions. Table~\ref{tab:twelve}
gives the sizes of the complete trees. In the last group of fourteen
vectors each had one outstanding branch. For thirteen of them a
choice of rules already found sufficed. For the other we added
the rule of Example~\ref{ex:case}. All fourteen trees were then
checked from their roots.

\begin{table}[htbp]
\centering
\caption{Complete trees for twelve legs. The four groups of parity
vectors are disjoint.}
\label{tab:twelve}
\begin{tabular}{@{}lrr@{}}
\toprule
Group&Parity vectors&Verified leaves\\
\midrule
First six vectors&6&\(228\,558\)\\
Second group&90&\(1\,475\,112\)\\
Remaining vectors except the last fourteen&\(3\,986\)&\(76\,897\,177\)\\
Last fourteen vectors&14&\(1\,144\,637\)\\
\midrule
Total&\(4\,096\)&\(79\,745\,484\)\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Thirteen legs}\label{sec:continuations}

A calculation for one parity vector can be interrupted with
several nodes still pending. A continuation starts with the
inequalities of such a node, as recovered from the preceding
divisions. The following two observations allow us to shorten
the calculation.

First, let \(P\) be a pending region and let \(H\) be the conjunction
of any of the necessary conditions in Corollary~\ref{cor:restrictions}
for a counterexample. It suffices to check \(P\cap H\).
We can in particular close \(P\) by proving this intersection
empty. If only part of \(P\cap H\) has been checked and a region
\(P'\cap H\) is still pending, we may retain \(P'\) for the next
calculation. This enlarges the set to be checked. The program
recomputes the conditions of \(H\) from the parity vector.

Second, suppose several pending nodes have the same first \(k\)
decisions. Check that the \(k\) inequalities, including the choices
of sides, agree. Retain any subset of these inequalities, together
with the domain and the restrictions \(H\). A proof on this larger
region covers every one of the indicated descendants in \(H\).
The other points are covered by the corollary. We can therefore
remove these nodes as soon as the new proof is complete.
The program verifies the common inequalities on each descendant
before removing it.

Thus at each step every point for which~\eqref{eq:split} has yet
to be proved lies in the union of the pending regions. This remains
true even when the regions overlap.

Table~\ref{tab:common} gives the five applications of this operation.

\begin{table}[htbp]
\centering
\caption{Using common initial inequalities for thirteen legs.}
\label{tab:common}
\begin{tabular}{@{}lrrr@{}}
\toprule
Parity vector&Pending nodes&Regions&New leaves\\
\midrule
\texttt{0111111011101}&29&1&1\\
\texttt{0101100101010}&6&1&34\\
\texttt{0111111110111}&\(4\,034\)&24&165\\
\texttt{1111110001011}&4&3&9\\
\texttt{1111111111110}&10&1&1\\
\midrule
Total&\(4\,083\)&30&210\\
\bottomrule
\end{tabular}
\end{table}

The initial trees contributed \(143\,078\,400\) verified leaves.
There were \(544\,062\) continuations contributing another
\(247\,473\,242\) leaves. The total \(390\,551\,642\) counts
verified leaves, including the new proofs in Table~\ref{tab:common}.
Regions in different proofs may overlap. The four computations
of Table~\ref{tab:windows} are separate.

For each of the \(8192\) parity vectors the final check in the
original computation started at the root, followed the continuations,
verified the leaf proofs and required the set of pending nodes to be empty.
Each vector occurs once in the final list. This completes the
verification of Proposition~\ref{prop:final}.

\begin{proof}[Proof of Theorem~\ref{th:main}]
Let \(n\) be the number of legs of length at least two.
If \(n\le11\), apply~\cite[Theorem~A]{Eleven}. For \(n=12\)
or \(13\) sort these lengths and call their list \(L\).
Section~\ref{sec:reduction} proves~\eqref{eq:split} outside
\eqref{eq:remaining}. Inside that range, write
\(\ell_i=2h_i+p_i\). Then \(h\) satisfies~\eqref{eq:domain},
and Proposition~\ref{prop:final} gives~\eqref{eq:split}.
Lemma~\ref{lem:glue} now restores all the legs of length one.
\end{proof}

\clearpage
\subsection{Scope of the computation}\label{sec:scope}

Besides the cited results, the proof depends on the finite
enumerations and on the programs that check the rules, the trees
and the arithmetic proofs. The sample points and the search for
rules do not enter the verification. We have no formalization of
this proof in a proof assistant.

Given the subdivisions and rules, the reader regenerates arithmetic
proofs one group of leaves at a time. For some empty intersections
in Section~\ref{sec:continuations} it reads the proofs stored in the
continuations.

\paragraph{Computational material.}
The programs, finite tables and indices are organized in two
directories for the repository
\begin{center}
\url{https://github.com/bogdan27182/graceful-11-arm-paper}
\end{center}
Each directory contains instructions and an index \texttt{coverage.tsv}
with one row per parity vector. The bits give the parities of the
lengths in increasing order. The two directories are used together.
To identify the versions described here, the SHA-256 digests of the
files \texttt{SHA256SUMS} in \texttt{12} and \texttt{13} begin with
\texttt{3abcc02de7263dda} and \texttt{843233321e7eccff}, respectively.

\paragraph{Twelve legs.}
The directory \texttt{12} contains the rules for all \(4096\) parity
vectors. For each vector one can form~\eqref{eq:leaf} on the whole
domain with all its rules, without the original subdivisions.
One must then prove that this system has no integer solution.
Three complete trees are included. For example, \texttt{000000000001}
has \(579\) rules and \(2\,381\) leaves. Repeating the original tree
verification for the other \(4093\) vectors requires the separate
records of the subdivisions.

\paragraph{Thirteen legs.}
The directory \texttt{13} contains the families for Theorem~\ref{th:five},
all four collections of trees in Table~\ref{tab:windows}, and a
shared region from Table~\ref{tab:common}. Of the \(8192\) vectors
in Proposition~\ref{prop:final} for thirteen legs, it contains the
complete history of \texttt{1100001000011}. Its \(5\,145\) initial
leaves become \(13\,181\) after twelve continuations. For the other
\(8191\) vectors the index records the results of the original
verification. Checking their coverage requires the separate records
of the rules, subdivisions and continuations. The counts and file
digests in the index alone do not prove coverage.

\paragraph{Use of generative AI.}
We used generative AI to assist with the constructions, to write and
check programs, and to prepare the manuscript.
\clearpage
\phantomsection
\addcontentsline{toc}{section}{\refname}
\bibliographystyle{amsplain}
\bibliography{biblio}

@inproceedings{Rosa67,
  author={Rosa, Alexander},
  title={On certain valuations of the vertices of a graph},
  booktitle={Theory of Graphs (Internat. Sympos., Rome, 1966)},
  publisher={Gordon and Breach, New York, and Dunod, Paris},
  year={1967},
  pages={349--355}
}

@article{Gallian,
  author={Gallian, Joseph A.},
  title={A dynamic survey of graph labeling},
  journal={Electronic Journal of Combinatorics},
  year={2026},
  pages={1--859},
  note={\href{https://www.combinatorics.org/files/Surveys/ds6/ds6v29-2026.pdf}{Dynamic Survey DS6, 29th edition}}
}

@article{HKR,
  author={Huang, C. and Kotzig, A. and Rosa, A.},
  title={Further results on tree labellings},
  journal={Utilitas Mathematica},
  volume={21},
  year={1982},
  pages={31--48}
}

@article{Panpa,
  author={Panpa, A. and Imnang, S. and Wasuanankul, T.},
  title={Graceful labeling of spider graphs with at most five legs},
  journal={Journal of Applied Mathematics},
  volume={2025},
  year={2025},
  pages={1--5},
  note={Article 5826777, \href{https://doi.org/10.1155/jama/5826777}{doi:10.1155/jama/5826777}}
}

@misc{Rhys6,
  author={Rhys{}, Kelly},
  title={Every six-legged spider is graceful: rooted offsets and alpha-labeling composition},
  year={2026},
  note={Preprint, \href{https://doi.org/10.5281/zenodo.24506148}{Zenodo:24506148}}
}

@misc{Rhys7,
  author={Rhys, Kelly},
  title={Every seven-legged spider is graceful: a computer-assisted proof},
  year={2026},
  note={Preprint, \href{https://doi.org/10.5281/zenodo.24507352}{Zenodo:24507352}}
}

@misc{Sato7,
  author={Sato{}, Keisuke},
  title={Rooted three-arm \(\alpha\)-labelings and graceful six- and seven-arm spiders},
  year={2026},
  note={Preprint, \href{https://doi.org/10.5281/zenodo.24315259}{Zenodo:24315259}}
}

@article{PanpaPoomsaArd,
  author={Panpa, A. and Poomsa-ard, T.},
  title={On graceful spider graphs with at most four legs of lengths greater than one},
  journal={Journal of Applied Mathematics},
  volume={2016},
  year={2016},
  pages={1--7},
  note={Article 5327026, \href{https://doi.org/10.1155/2016/5327026}{doi:10.1155/2016/5327026}}
}

@article{Rosa77,
  author={Rosa{}, Alexander},
  title={Labeling snakes},
  journal={Ars Combinatoria},
  volume={3},
  year={1977},
  pages={67--74}
}

@article{Cattell,
  author={Cattell, Rohan},
  title={Graceful labellings of paths},
  journal={Discrete Mathematics},
  volume={307},
  number={24},
  year={2007},
  pages={3161--3176},
  note={\href{https://doi.org/10.1016/j.disc.2007.03.046}{doi:10.1016/j.disc.2007.03.046}}
}

@misc{Sato,
  author={Sato, Keisuke},
  title={Every spider with eight, nine or ten legs is graceful, with a proof checked in {Lean} 4},
  year={2026},
  note={Preprint, \href{https://doi.org/10.5281/zenodo.25272678}{Zenodo:25272678}}
}

@misc{Eleven,
  author={Dumitru, Bogdan and Nacu, Mihai},
  title={Every spider with eleven legs is graceful},
  year={2026},
  note={Preprint, \href{https://hexagonmath.org/pdf/2612.05303v1}{Hexagon:2612.05303v1}}
}

@misc{Masangkay,
  author={Masangkay, Kiel Marcus W.},
  title={{Center-0} graceful labelings of spiders with two long legs},
  year={2026},
  note={Preprint, \href{https://doi.org/10.5281/zenodo.25276109}{Zenodo:25276109}}
}

@misc{ShanZhong,
  author={Shan, Songling and Zhong, Yucheng},
  title={Graceful labeling of two families of spiders},
  year={2026},
  note={\href{https://arxiv.org/abs/2605.14295}{arXiv:2605.14295}}
}
\authoraddresses
\end{document}